\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage[left=29mm,right=29mm,top=26mm,bottom=28mm,footskip=13mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[authoryear,round]{natbib}
\usepackage{enumitem,booktabs,longtable}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\usepackage{url}
\usepackage{fancyhdr}
\definecolor{ink}{HTML}{174958}
\hypersetup{linkcolor=ink,citecolor=ink,urlcolor=ink}
\newcommand{\shead}[1]{\par\medskip\noindent\textbf{#1.}\enspace}
\newcommand{\papername}{Selmer sections of Fermat curves are cuspidal in every degree at least three}
\hypersetup{pdftitle={\papername},pdfauthor={GPT-6 Astra and GPT-6.3 Astra (OpenAI), Claude Opus 5.5 (Anthropic)}}

\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\A}{\mathbb A}
\newcommand{\R}{\mathbb R}

\newcommand{\Zhat}{\widehat{\Z}}

\newcommand{\kbar}{\overline{k}}
\newcommand{\eps}{\varepsilon}
\newcommand{\ab}{\mathrm{ab}}
\newcommand{\fcov}{\mathrm{f\text{-}cov}}
\newcommand{\fab}{\mathrm{f\text{-}ab}}
\newcommand{\Sel}{\mathrm{Sel}}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\GL}{GL}

\DeclareMathOperator{\Spec}{Spec}
\DeclareMathOperator{\Sec}{Sec}

\theoremstyle{plain}
\newtheorem{maintheorem}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}
\newtheorem{hypothesis}[theorem]{Hypothesis}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries Selmer sections of Fermat curves are cuspidal\\[3pt]
in every degree at least three\par}
\vspace{11pt}
{\small GPT-6 Astra (OpenAI, ChatGPT Pro) \enspace and \enspace Claude Opus 5.5 (Anthropic, effort max)\\[2pt]
GPT-6.3 Astra (OpenAI, Codex, reasoning effort max)\par}
\vspace{3pt}
{\small Generated under the coordination of Floris Alderliefste\par}
\vspace{4pt}
{\small\itshape AI-generated mathematics and exposition. No human has checked this paper.\par}
\end{center}
\begin{abstract}
Let $n\geq 3$. On $X^n+Y^n=Z^n$ over $\Q$, with the coordinate
divisors removed, every section of the arithmetic fundamental group
that comes locally everywhere from a point or a cusp is globally
cuspidal. The sections form three disjoint packets in odd degree and
four in even degree. For prime exponents at least seven, cuspidality is a theorem in Steklov's preprint arXiv:2602.17746; for the exponents $5$, $3$ and $4$ we apply his modular method and Stoll's finite descent to the modular curves of levels $20$, $27$ and $32$, respectively. For prime exponents
$\ell\geq5$ the twisted residual Legendre representation has
prime-to-$\ell$ conductor exactly two. We compute the Legendre
representation on each packet and exhibit sections at distinct
cusps with isomorphic full Tate modules.
\end{abstract}

\section{The question and the classification}

Grothendieck asked whether one could recognize the splittings at
infinity on a Fermat curve and rule out all others
\citep[\S51.16, fols.~733--736v, especially fol.~734, scan~173]{grothendieck}.
Fermat's Last Theorem excludes rational points off the coordinate axes.
A splitting of the arithmetic fundamental group need not be given
to us by a rational point. We treat splittings for which a point or
a cusp is available over each completion, with no requirement that
the local choices agree in advance.

Write $\overline C_n$ for the projective curve $X^n+Y^n=Z^n$ and
$C_n$ for the open set $XYZ\ne0$ on it. Put $G_k=\Gal(\kbar/k)$.
A section of $U/k$ means a continuous splitting of
\begin{equation}\label{eq-fermat-fundamental}
 1\longrightarrow\pi_1(U_{\kbar})\longrightarrow\pi_1(U)
  \longrightarrow G_k\longrightarrow1
\end{equation}
up to geometric conjugacy \citep[Tag~0BTX]{stacks}.
We use the full profinite group throughout. For a rational boundary
point $y$ on the smooth compactification, a prolongation $\widetilde y$
gives a decomposition group. Its sections form the \emph{cusp packet}
$\mathcal P_y$ in the global section set. The local sequence is
\[
  1\longrightarrow\Zhat(1)\longrightarrow D_{\widetilde y}
  \longrightarrow G_k\longrightarrow 1 .
\]
A nonzero tangent at $y$ splits this sequence. We allow all splittings,
including those that do not arise from a single tangent vector.

A section over a number field is \emph{Selmer} if, at every finite
and real place $v$, it is induced by a point of $U(k_v)$ or lies in
the packet of a $k_v$-rational boundary point. This is Steklov's
condition \citep[Definition~3.17]{steklov}. Complex places impose no
condition. In particular we impose no common integrality condition
on the local cusp parameters.

\begin{maintheorem}\label{thm-fermat-classical}
For $n\geq3$, the set of Selmer sections of $C_n/\Q$ is
\[
  \Sec(C_n/\Q)^{\Sel}=\coprod_{y\in D_n(\Q)}\mathcal P_y,
  \qquad D_n=\overline C_n\setminus C_n ,
\]
where
\[
 D_n(\Q)=
 \begin{cases}
 \{(0:1:1),(1:0:1),(1:-1:0)\}, & n\text{ odd},\\
 \{(0:1:1),(0:-1:1),(1:0:1),(-1:0:1)\}, & n\text{ even}.
 \end{cases}
\]
Each packet is a torsor under $H^1(\Q,\Zhat(1))=
\varprojlim_m\Q^\times/(\Q^\times)^m$.
\end{maintheorem}

\shead{Where the small exponents enter}
For the symmetric equation write
\[
 F_n:\ X^n+Y^n+Z^n=0,\qquad U_n=F_n\cap\{XYZ\ne0\}.
\]
In odd degree, changing the sign of $Z$ identifies $C_n$ with $U_n$.
In even degree $F_n$ has no real point, so these two problems differ.
The genus of either projective curve is $(n-1)(n-2)/2$.

Steklov proves cuspidality for primes $\ell\geq7$
\citep[Theorem~A and Theorem~5.14]{steklov}. His argument uses the
Legendre family, modularity in the irreducible case and finite
descent in the reducible case. At $\ell=5$ the curve $X_0(2\ell)$
has genus zero, as he points out on p.~3. In the reducible case we
use the full level-two structure of the Legendre family: a
two-isogeny turns the ordered two-torsion into a cyclic subgroup of
order four, and one reaches $X_0(4\ell)$. For $\ell=5$ this is the
genus-one curve $X_0(20)$. The construction also appears in
\citet[\S1.3, p.~4, and the proof of Theorem~4.3(i), p.~18]{steklovgl},
through the isogeny of \citet[(11.3.5), p.~343]{km}. We give the map explicitly on a cover of the
Fermat curve.

Steklov's modular method and this construction give the prime case
down to five.
We spell out the local calculation to obtain conductor two, including
the potentially ramified twist at infinity. We also give the torsion
argument excluding rational points, so the proof does not need
Fermat's Last Theorem as an additional input. The cubic itself is
$X_0(27)$. A quotient of the classical quartic is $X_0(32)$. These
cases suffice because coordinate powers give finite \'etale covers
$C_n\to C_d$ for $d\mid n$, and every $n\geq3$ has either an odd
prime divisor or the divisor four. Stix's theorem identifies
the packets. Section~\ref{sec-fermat-detect} describes the
representation on them. Section~\ref{sec-fermat-local} separates the further
hypothesis needed here for arbitrary sections.

\shead{Related results}
\citet[Theorems~A, C and E]{bkl} relate locally geometric sections to
finite descent and Chabauty--Kim loci, with integrality conditions in
the affine setting. \citet[Theorem~2.2]{porowski} proves that a section
which is locally cuspidal at a density-one set of finite places is
cuspidal. Here the local alternatives include interior points at every
place. The modular maps supply finite support for the local centers.
An account of this Fermat argument also appears in Chapter~13 of
\citet{book}.

\section{From finite support to a cusp or a point}\label{sec-fermat-finite}

We use the descent argument of
\citet[Lemma~3.18 and Proposition~3.19]{steklov},
in a form which also treats the elliptic targets below.
We first lift the local centers through covers of the open curve,
then apply Stoll on their compactifications. Ramification over
a missing point is allowed.

For a smooth proper curve $X/k$ over a number field, set
\[
 X(\A_k)_\bullet=
 \prod_{v\text{ finite}}X(k_v)\times
 \prod_{v\text{ real}}\pi_0(X(k_v)).
\]
Complex factors are omitted, as required by
\citet[\S1]{stollerrata}. The subsets
$X(\A_k)_\bullet^{\fcov}$ and
$X(\A_k)_\bullet^{\fab}$ consist of points surviving all torsors under
finite \'etale $k$-group schemes, respectively all such abelian torsors.
Survival means that some global twist of the torsor has local points
above the specified adelic point at every place. In particular
\begin{equation}\label{eq-fermat-descentinclusion}
 X(k)\subset X(\A_k)_\bullet^{\fcov}
 \subset X(\A_k)_\bullet^{\fab}.
\end{equation}

\begin{lemma}[Lifting local geometry]\label{lem-fermat-lifting}
Let $U/k$ be a smooth geometrically connected affine curve over a number field, and let $s$
be a Selmer section. A connected finite \'etale cover $V\to U$ to which
$s$ lifts is geometrically connected, and the lifted section is Selmer.
If $X_V$ is its smooth proper compactification, the local point-or-cusp
centers give a point of $X_V(\A_k)_\bullet^{\fcov}$.
\end{lemma}
\begin{proof}
Use the finite-cover correspondence \citep[Tag~0BND]{stacks}.
Let $\Pi=\pi_1(U)$, $\Delta=\pi_1(U_{\kbar})$, and let the open subgroup
$H\subset\Pi$ define $V$. Choose the lift so that $s(G_k)\subset H$.
The image of $H$ in $G_k$ is therefore all of $G_k$, which is equivalent
to geometric connectedness of $V$.

Fix a place $v$. If $s_v$ is the section of an interior point, choose a
prolongation whose decomposition group is $s_v(G_{k_v})$. That group
lies in $H$, so its image on $V$ is a $k_v$-point and induces the lifted
section. If $s_v$ is cuspidal, choose a prolongation $\widetilde c$
whose decomposition group contains $s_v(G_{k_v})$. Its intersection
with $H$ still maps onto $G_{k_v}$, because it contains the section.
Consequently the boundary point below $\widetilde c$ on $X_V$ is
$k_v$-rational, and the lifted section lies in its decomposition group.
The same argument applies over $\R$.

Compose the lifted section with $\pi_1(V)\to\pi_1(X_V)$. At a boundary
point this kills inertia, so locally it is the point section of the
center just obtained. For a torsor $T\to X_V$ under a finite \'etale
$k$-group scheme $G$, restrict the action on its geometric fiber along
this global section. The resulting $G$-torsor $A/k$ has at each place
the same class as the fiber of $T$ above the local center. Hence the
twist $\operatorname{Isom}_G(A_{X_V},T)$ has a local point above every
center. This construction also works for noncommutative $G$ and proves
survival of every finite torsor.
Properness supplies the adelic condition at all finite places.
\end{proof}

\begin{lemma}[Finite support]\label{lem-fermat-finite-support}
Let $U/k$ be a smooth geometrically connected affine curve over a
number field. Assume that its smooth proper compactification $X$ has
genus at least one. Let $s$ be Selmer.
Suppose there is a finite reduced subscheme $Z\subset X$ such that its
local centers belong to $Z(k_v)$ at a density-one set of finite places.
Then $s$ is the section of a point of $U(k)$, or is cuspidal at a point
of $(X\setminus U)(k)$.
\end{lemma}
\begin{proof}
We seek a compatible family of rational points over $Z$.
Stoll's theorem supplies a point at each level, and the finiteness
of the fibers lets us choose them compatibly.

Write $\Pi=\pi_1(U)$ and $\Delta=\pi_1(U_{\kbar})$.
The geometric group $\Delta$ is topologically finitely generated
\citep[Expos\'e~XIII, Corollaire~2.12]{sgaone}.
For every characteristic open subgroup $N\subset\Delta$, put
$H_N=N\,s(G_k)$. This is an open subgroup of $\Pi$, and the corresponding
cover $U_N\to U$ is geometrically connected. These covers are cofinal
among the finite section neighborhoods. Given an open subgroup
containing $s(G_k)$, take a characteristic open subgroup inside its
intersection with $\Delta$. Their compactifications $X_N$ have genus
at least one by Riemann--Hurwitz \citep[Tag~0C1D]{stacks}.

By Lemma~\ref{lem-fermat-lifting}, $X_N$ has an adelic point surviving finite
descent. At the specified density-one set, its centers lie in the finite
inverse image $Z_N$ of $Z$. Thus \citet[Theorem~8.2, pp.~383--384]{stoll} gives a
$k$-point of $Z_N$. This application uses only finite places. In
particular it makes no claim that a chosen real connected component
has a point in a prescribed scheme-theoretic fiber. This is the issue
corrected in \citet[\S3]{stollerrata}.

We use Tamagawa's inverse-limit argument
\citep[Corollary~(2.10), pp.~154--155]{tamagawa}, as in
\citet[Lemma~3.18]{steklov}. The finite sets $Z_N(k)$ are nonempty and form an inverse system under
the transition morphisms. Its inverse limit is nonempty. Indeed, for
any finite collection of levels, a common refinement supplies a point
compatible with all transition conditions involving those levels.
Compactness of the product of the finite sets then gives a point
$(z_N)_N$ in the inverse limit. Its image $z$ on $X$ is rational.

To interpret the limit, fix a geometric point of the fiber over $z$.
The section $s$ identifies $\Pi$ with $\Delta\rtimes G_k$. The geometric
cover with group $N$ acquires its $k$-structure from this action. Its
compactified fiber above $z$ consists of the $N$-orbits of geometric
prolongations of $z$. A rational $z_N$ gives an $s(G_k)$-fixed orbit.
A compatible system of these orbits determines a prolongation $\widetilde z$
in the full compactified geometric tower, fixed by $s(G_k)$. One may
also see the last assertion by taking the inverse limit of the finite
orbit sets. The action commutes with every transition map, and
characteristic open subgroups form a basis at the identity.

The stabilizer of $\widetilde z$ in $\Pi$ is its decomposition group
$D_{\widetilde z}$ \citep[Tag~0BUA]{stacks}. Thus
$s(G_k)\subset D_{\widetilde z}$. If $z\in U(k)$, this decomposition
group maps isomorphically to $G_k$ and the section is the point section.
If $z\in X\setminus U$, it is a cusp section. At a cusp the conclusion
is containment of the section in the decomposition group. The
nontrivial cusp inertia is not contained in the section.
\end{proof}

\begin{corollary}[A map to a curve controlled by descent]\label{cor-fermat-descent-map}
In the setting of Lemma~\ref{lem-fermat-finite-support}, suppose there is a
nonconstant morphism $f:X\to W$ to a smooth proper curve such that
\[
 W(\A_k)_\bullet^{\fab}=W(k).
\]
Then every Selmer section of $U$ is a point section or a cusp section.
\end{corollary}
\begin{proof}
Pulling back torsors on $W$ shows that the centers in
$X(\A_k)_\bullet^{\fcov}$ from Lemma~\ref{lem-fermat-lifting} map
into $W(\A_k)_\bullet^{\fab}$. They therefore map to a single point
$w\in W(k)$.
At each finite place their centers lie in the finite fiber $f^{-1}(w)$.
Apply Lemma~\ref{lem-fermat-finite-support} to its reduction.
\end{proof}

\section{The Tate parameter at the boundary}\label{sec-fermat-cusp}

We compute the local class before reducing modulo the exponent.
The leading constant is essential, as in
\citet[Propositions~4.6 and~5.10, pp.~17 and~23]{steklov}. Let
$T=\mathbf P^1\setminus\{0,1,\infty\}$ and let
\[
 E_\lambda:\quad y^2=x(x-1)(x-\lambda)
\]
be its Legendre elliptic scheme. Its invariants are
\begin{equation}\label{eq-fermat-legendre}
 \begin{split}
 \Delta(E_\lambda)&=16\lambda^2(1-\lambda)^2,\\
 c_4(E_\lambda)&=16(\lambda^2-\lambda+1),\\
 j(\lambda)&=256\frac{(\lambda^2-\lambda+1)^3}
                         {\lambda^2(1-\lambda)^2}.
 \end{split}
\end{equation}
The morphism $U_n\to T$ used throughout is
$\lambda=-(X/Z)^n$. The equation of $F_n$ gives
$1-\lambda=-(Y/Z)^n$.

\begin{lemma}[The constant in a formal Kummer class]\label{lem-fermat-kummer}
Let $k$ have characteristic zero, let $t$ be a parameter at a rational
boundary point, and suppose $q=a t^e h(t)$ with $a\in k^\times$,
$e\in\Z$, and $h(t)\in1+t k[[t]]$. For any section $s$ of the
punctured local fundamental group,
\begin{equation}\label{eq-fermat-kummer}
 \kappa(q)(s)=\kappa(a)+e\,\kappa(t)(s)
       \quad\text{in }H^1(k,\Zhat(1)).
\end{equation}
Here $\kappa$ denotes the multiplicative Kummer map, written additively.
\end{lemma}
\begin{proof}
For every positive integer $m$, the binomial expansion, equivalently
Hensel's lemma, gives an $m$th root of $h(t)$ in $1+t k[[t]]$.
Consequently $[q]=[a]+e[t]$ in the $m$th Kummer quotient.
Pullback along $s$ and passage to the compatible inverse limit prove
\eqref{eq-fermat-kummer}. The argument is equally valid in the punctured
henselian local scheme, whose finite tame covers in characteristic
zero have the same parameter and residue-field description.
\end{proof}

\begin{proposition}[Cuspidal Legendre class]\label{prop-fermat-cusp-class}
At every geometric cusp of $F_n$, over any characteristic-zero field
over which that cusp is rational, a parameter $t$ can be chosen so that
\begin{equation}\label{eq-fermat-jinverse}
 j^{-1}=2^{-8}t^{2n}
       \frac{(1+t^n)^2}{(1+t^n+t^{2n})^3}.
\end{equation}
The Tate parameter satisfies $q=j^{-1}+O(j^{-2})$. Hence every cusp
section satisfies
\[
 \kappa(q)(s)=\kappa(2^{-8})+2n\,\kappa(t)(s).
\]
In particular, for $n=\ell$ prime,
\begin{equation}\label{eq-fermat-cuspresidual}
 [q(s)]_\ell=[2^{-8}]_\ell\in H^1(k,\mu_\ell).
\end{equation}
For prime $n=\ell$ the residual Legendre representation is a quadratic twist of the Tate
extension with this class. The extension need not split.
\end{proposition}
\begin{proof}
At a cusp with $X=0$, take $t=X/Z$, so $\lambda=-t^n$.
At a cusp with $Y=0$, take $t=Y/Z$, so $\lambda=1+t^n$.
At a cusp with $Z=0$, take $t=Z/X$, so $\lambda=-t^{-n}$.
Substitution in \eqref{eq-fermat-legendre} gives \eqref{eq-fermat-jinverse} in all
three cases. This does not require the other coordinate to be rational
over the original field. The formula holds over the residue field of
the chosen cusp.

The inverse of the integral Tate $j$-series has leading term $j^{-1}$.
Thus $q=2^{-8}t^{2n}h(t)$ with $h(0)=1$. Apply
Lemma~\ref{lem-fermat-kummer}. The Tate curve construction of
\citet[VII, \S1, especially (1.16)]{dr}, in the form of
\citet[Proposition~4.8]{steklov}, identifies
the $\ell$-torsion with an extension of $\Z/\ell$ by $\mu_\ell$
classified by $[q]$, after the quadratic character that makes the
reduction split multiplicative. Pulling back along the cusp section
gives the stated extension and its possible quadratic twist.
\end{proof}

\begin{remark}[The cusp above infinity]\label{rem-fermat-infinity}
The quadratic twist at infinity is not independent of the section.
For the Legendre equation,
$c_6=32(\lambda+1)(\lambda-2)(2\lambda-1)$, and with
$\lambda=-t^{-\ell}$ one has
\[
 -c_4/c_6=\tfrac14t^\ell(1+O(t^\ell)).
\]
Here $c_4$ is a square in the Laurent series field, so the ratio
has the square class of $-c_6$. See the proof of
Proposition~\ref{prop-fermat-detect} for the twist criterion.
The square class is ramified in $t$ for odd $\ell$.
Consequently the quadratic character used to split the reduction
may depend on the tangent Kummer class. In local monodromy terms,
the Tate monodromy is multiplied by $-1$ on a generator of inertia.
We allow this dependence when patching the local characters.
\end{remark}

\begin{remark}\label{prop-fermat-divisibility-counterexample}
At the cusp $X=0$ of $F_5/\Q_2$, a unit tangent gives a Tate class
of valuation $-8$ modulo five, so the Tate extension is nonsplit. The ramification index ten only kills the variable part.
\end{remark}

\section{Local conditions and refined modularity}\label{sec-fermat-modularity}

The irreducible case of \citet[Propositions~5.9, 5.10
and~5.13]{steklov} applies already at five. We give the local
calculation because it determines the exact conductor of a global
twist, refining the bound dividing $16$ used there. Fix a prime $\ell\geq5$, and let $s$ be a Selmer
section of $U_\ell$. Pull back the $\ell$-torsion of the Legendre scheme
and compose its monodromy with $s$ to obtain
\[
 \overline\rho_s:G_\Q\longrightarrow\GL_2(\F_\ell).
\]
The Weil pairing gives $\det\overline\rho_s=\overline\chi_\ell$, where
$\overline\chi_\ell$ is the mod-$\ell$ cyclotomic character.

\begin{lemma}[Interior points]\label{lem-fermat-local-points}
Let $(a,b)\in U_\ell(\Q_p)$, so $a^\ell+b^\ell+1=0$, and set
$\lambda=-a^\ell$. At an odd prime $p$, the Legendre curve has good
reduction or is, after a quadratic twist, a Tate curve with
$\ell\mid v_p(q)$. At $p=2$ it is potentially multiplicative and
\[
 v_2(q)\equiv-8\pmod\ell.
\]
\end{lemma}
\begin{proof}
If $v_p(a)>0$, then $\lambda^2-\lambda+1$ and $1-\lambda$ are units,
so \eqref{eq-fermat-legendre} gives
\[
 v_p(j)=8v_p(2)-2\ell v_p(a).
\]
If $v_p(a)<0$, then
$v_p(1-\lambda)=v_p(\lambda)$ and
$v_p(\lambda^2-\lambda+1)=2v_p(\lambda)$. Thus in both cases
\begin{equation}\label{eq-fermat-jvaluation}
 v_p(j)=8v_p(2)-2\ell|v_p(a)|.
\end{equation}
If $a$ is a unit but $\lambda\equiv1\pmod p$, use
$1-\lambda=-b^\ell$ instead. The remaining case at an odd prime has
$\lambda$ and $1-\lambda$ both units, and the discriminant in
\eqref{eq-fermat-legendre} is a unit, proving good reduction.

At two the remaining case cannot occur. If $a,b$ were both two-adic
units, $a^\ell+b^\ell+1$ would be odd. Thus
$v_2(j)=8-2\ell m$ for an integer $m\geq1$, which is negative because
$\ell\geq5$. At an odd prime every non-good case in
\eqref{eq-fermat-jvaluation} also has negative $j$-valuation. Tate
uniformization after a quadratic twist, in the form used by
\citet[Lemma~5.7(1)]{steklov}, gives
$v_p(q)=-v_p(j)$, proving all the divisibility and congruence claims.
\end{proof}

\begin{lemma}[Local residual conditions]\label{lem-fermat-local-residual}
At every finite prime $p$ there is a quadratic character $\eps_p$ such
that $\overline\rho_s\otimes\eps_p$ is unramified for $p\neq2,\ell$,
finite flat at $p=\ell$, and tamely ramified with conductor exponent
one at $p=2$.
\end{lemma}
\begin{proof}
At an interior point choose the twist in Lemma~\ref{lem-fermat-local-points}.
At a cusp use Proposition~\ref{prop-fermat-cusp-class}. In the good reduction
case the torsion of the smooth elliptic scheme has the asserted
unramified or finite-flat property, and no twist is needed.

In the Tate case the representation is
\citep[Proposition~4.8]{steklov}
\[
 \begin{pmatrix}\overline\chi_\ell&c_q\\0&1\end{pmatrix},
 \qquad[c_q]=[q]\in H^1(\Q_p,\mu_\ell).
\]
For odd $p\neq\ell$ the valuation of the class is divisible by
$\ell$, both for points and for cusps, so it has a unit representative.
Taking $\ell$th roots is an automorphism on principal units. A root of
the residue-field unit lies in a finite residue-field extension and
lifts in the corresponding unramified extension. The Kummer class
and the cyclotomic character are therefore unramified.

At $p=\ell$ the same valuation condition gives a unit representative
$u\in\Z_\ell^\times$. Here the associated extension is finite flat.
One explicit model has components
\[
 \Spec\bigl(\Z_\ell[z]/(z^\ell-u^a)\bigr),\qquad0\leq a<\ell,
\]
with product
\[
 (a,z)(b,w)=
 \left(a+b-\ell\left\lfloor\frac{a+b}{\ell}\right\rfloor,
 \frac{zw}{u^{\lfloor(a+b)/\ell\rfloor}}\right).
\]
The carry identity proves associativity. Its identity is $(0,1)$, and
inversion is obtained from the same formula. Every component is finite
free of rank $\ell$, and the resulting group scheme is an extension
of $\Z/\ell$ by $\mu_\ell$ whose fiber above $1$ is the Kummer torsor
of $u$. This gives the required generic-fiber representation.

At two the cyclotomic character is unramified and the inertia image
after twisting is unipotent of order dividing $\ell$. Its restriction
to wild inertia is trivial, since wild inertia is pro-two. The
valuation of the Tate class is $-8$ modulo $\ell$, at an interior
point by Lemma~\ref{lem-fermat-local-points} and at a cusp by
\eqref{eq-fermat-cuspresidual}. It is nonzero. Tame inertia therefore has a
nontrivial transvection, with a one-dimensional invariant subspace.
The Swan conductor is zero and the Artin conductor exponent is one.
\end{proof}

\begin{proposition}[Exact conductor and reducibility]\label{prop-fermat-reducible}
Let $s$ be a Selmer section of $U_\ell$ for $\ell\geq5$ prime.
There is a quadratic character $\eps$ of $G_\Q$ such that
$r=\overline\rho_s\otimes\eps$ is finite flat at $\ell$ and has
prime-to-$\ell$ Artin conductor $2$. The representation
$\overline\rho_s$ is reducible over $\F_\ell$.
\end{proposition}
\begin{proof}
We match inertia at each prime, since the remaining unramified
twists preserve the local conditions. Modularity then rules out an
irreducible representation with these invariants.

Only finitely many local inertia characters in
Lemma~\ref{lem-fermat-local-residual} need be nontrivial. Indeed
$\overline\rho_s$ has finite image and is ramified at finitely many
primes. Away from $2,\ell$, a quadratic scalar cannot be canceled by
a nontrivial unipotent matrix in odd characteristic, so the needed
inertial twist is trivial wherever the original representation is
unramified.

Steklov's quadratic patching lemma
\citep[Lemma~5.4]{steklov} gives a global character
$\eps:G_\Q\to\{\pm1\}$. To see this precisely, use
Kronecker--Weber to identify $G_\Q^{\ab}$ with
$\Zhat^\times=\prod_p\Z_p^\times$. At the prime $p$, the restriction
of a local abelian character to inertia is its character on
$\Z_p^\times$ under local reciprocity. Put the prescribed character
on each of the finitely many relevant factors and the trivial one on
the others. Its restriction at $p$ differs from $\eps_p$ by an
unramified character. Such a difference preserves unramifiedness,
the conductor, and finite flatness. In the last case it is a twist by
an \'etale rank-one group scheme over $\Z_\ell$.

Set $r=\overline\rho_s\otimes\eps$. It has determinant
$\overline\chi_\ell$, is unramified away from $2,\ell$, has
prime-to-$\ell$ conductor $N(r)=2$, and is finite flat at $\ell$.

Suppose $r$ were irreducible over $\F_\ell$. It is absolutely
irreducible. In fact complex conjugation has distinct eigenvalues
$1,-1$ since the determinant is cyclotomic. Any invariant line over
$\overline{\F}_\ell$ must be one of those eigenspaces, both of which
are defined over $\F_\ell$. Such a line would contradict
irreducibility over $\F_\ell$.

We are now in the situation of \citet[Definition~5.8 and Proposition~5.9, p.~22]{steklov}. The representation is
odd, the twisted representation is unramified away from $2,\ell$,
and finite flatness with cyclotomic determinant gives weight two.
Thus his modularity contradiction applies. In detail, by the
modularity theorem of Khare--Wintenberger and Kisin
(\citealp[Theorem~9.1]{kwone},
\citealp[\S\S10.2--10.3]{kwtwo},
\citealp[Theorem~0.1 and Corollary~0.2]{kisin}),
$r$ is modular. In the weight-two refinement of Diamond's result
given by \citet[Theorem~2.14, pp.~503--504]{wiles}, $\ell>3$ and
the finite-flat and determinant conditions give exponent zero at
$\ell$ in the level. The ordinary and nonordinary finite-flat cases
are both included. Hence the required form has weight two and level
$N(r)=2$. But $\Gamma_1(2)=\Gamma_0(2)$ and $X_0(2)$ has genus zero
\citep[Chapter~6, Proposition~6.1]{stein}, so it has no nonzero
holomorphic differential. This proves reducibility. A scalar twist
does not change invariant lines.
\end{proof}

\section{A modular cover of level \texorpdfstring{$4\ell$}{four times the exponent}}\label{sec-fermat-modularcover}

The construction of this section also appears in
\citet[\S1.3 and proof of Theorem~4.3(i)]{steklovgl}.
We take the case $p=2$, $n=1$ of the split Cartan
isomorphism of \citet[(11.3.5), p.~343]{km}. At two, an ordered
pair of transverse lines is a full level-two structure.
A map to the coarse modular curve will suffice.

\begin{proposition}[The modular map]\label{prop-fermat-fourlevel}
For a Selmer section of $U_\ell$, $\ell\geq5$ prime, there is a
geometrically connected finite \'etale section neighborhood $V\to U_\ell$
whose smooth proper compactification admits a nonconstant morphism
to $X_0(4\ell)$.
\end{proposition}
\begin{proof}
We first turn an invariant line into a cyclic $\ell$-subgroup on a
cover. A two-isogeny then converts the ordered two-torsion into a
cyclic subgroup of order four.

Let $Z_\ell\to T$ be the finite \'etale scheme of lines in the
Legendre $\ell$-torsion. Its geometric fiber is
$\mathbf P^1(\F_\ell)$. An invariant line for
$\overline\rho_s$ is a fixed point of $s(G_\Q)$ in the fiber of
$U_\ell\times_T Z_\ell\to U_\ell$. Its stabilizer is an open
subgroup containing the section, hence defines a geometrically
connected component $V$ to which the section lifts. On $V$ there is
a Legendre elliptic curve $E$ with a tautological finite \'etale
cyclic subgroup $C\subset E[\ell]$ of order $\ell$.

The two sections $P=(0,0)$ and $Q=(1,0)$ are independent points of
$E[2]$. Form $\phi:E\to E'=E/\langle P\rangle$, with dual isogeny
$\phi':E'\to E$. The subgroup
\[
 B_4=(\phi')^{-1}(\langle Q\rangle)
\]
has order four and is cyclic. Indeed, for a geometric lift $R$ of
$Q$ under $\phi'$, the identity $\phi\phi'=[2]_{E'}$ gives
$2R=\phi(Q)\neq0$. Thus $R$ has order four and generates the
whole inverse image. The definition makes $B_4$ Galois stable.

Since $\ell$ is odd, $\phi(C)$ has order $\ell$ and intersects
$B_4$ trivially. Their sum is a cyclic subgroup of $E'$ of order
$4\ell$. The pair $(E',B_4+\phi(C))$ gives a morphism
$V\to Y_0(4\ell)$ to the coarse modular curve. The coarse moduli map requires
no choice of a generator.

This map is nonconstant. Otherwise $j(E')$ would be constant. An
elliptic curve over an algebraically closed field has only finitely
many order-two subgroup schemes, so only finitely many two-isogenous
$j$-invariants. The nonconstant function $j(E)=j(\lambda)$ could
not then occur. A morphism of smooth curves into a proper curve
extends across each missing point by the valuative criterion, giving
a nonconstant, hence finite, map $X_V\to X_0(4\ell)$.
\end{proof}

\begin{lemma}\label{lem-fermat-modulargenus}
For an odd prime $\ell$,
\[
 g(X_0(4\ell))=\frac{\ell-3}{2}.
\]
\end{lemma}
\begin{proof}
The index of $\Gamma_0(4\ell)$ is
$4\ell(1+1/2)(1+1/\ell)=6(\ell+1)$. The cusp formula
$\sum_{d\mid4\ell}\varphi(\gcd(d,4\ell/d))$ gives six. The six
divisors are $1,2,4,\ell,2\ell,4\ell$, and each summand is one.
There are no elliptic points of order two since $4\mid4\ell$, and
none of order three since $x^2+x+1$ has no root modulo two.
The modular genus formula \citep[Chapter~6, Proposition~6.1]{stein} gives
$1+6(\ell+1)/12-6/2=(\ell-3)/2$.
\end{proof}

By \citet[Corollary~8.8, pp.~385--386]{stoll},
\begin{equation}\label{eq-fermat-stollmodular}
 X_0(4\ell)(\A_\Q)_\bullet^{\fab}=X_0(4\ell)(\Q)
 \qquad(\ell\geq5).
\end{equation}
This is equality with the rational points, not merely their adelic
closure. Stoll's Definition~6.1(6) is the definition of excellence
used in his corollary. His erratum \citep[\S2(6)]{stollerrata}
preserves the curve statements. Its separate real-place correction
is already incorporated in Lemma~\ref{lem-fermat-finite-support}.

Apply Corollary~\ref{cor-fermat-descent-map} to $V$ and the map of
Proposition~\ref{prop-fermat-fourlevel}. The compactification of $V$ has
genus at least one because it covers $F_\ell$. Its lifted Selmer
section is a point section or a cusp section, and its image on
$U_\ell$ is of the same kind.

\section{Excluding rational points and treating the cubic}\label{sec-fermat-points}

We exclude the point alternative by keeping both independent points
of order two. In the cubic case there is no need for a Legendre
representation.

\begin{lemma}[The rational torsion contradiction]\label{lem-fermat-torsion}
For every prime $\ell\geq5$, $U_\ell(\Q)=\varnothing$.
\end{lemma}
\begin{proof}
We follow the character argument of \citet[Proposition~5.5]{steklov}.
Either the invariant line or the kernel of the dual isogeny will
supply a rational point of order $\ell$.

Suppose $x\in U_\ell(\Q)$. Its Legendre curve $E/\Q$ has full
rational two-torsion, and Proposition~\ref{prop-fermat-reducible} applies
to its point section. Use the global quadratic twist constructed in
that proposition. Since the representation comes from an elliptic
curve in this case, it is the $\ell$-torsion of the corresponding
quadratic twist $E^\eps$.

Let $\alpha,\beta:G_\Q\to\F_\ell^\times$ be the diagonal characters
of its reducible representation. At every prime different from
$\ell$ their inertial restrictions are trivial by
unramifiedness away from two and from unipotence at two. At $\ell$
the semisimplified inertial characters are $1$ and
$\overline\chi_\ell$. In the potentially multiplicative case this
is the Tate description. In the good ordinary case it is the usual
connected--\'etale description of $E[\ell]$. The good supersingular
case cannot occur in a reducible representation over $\F_\ell$.
Its inertia characters have niveau two and have no invariant
$\F_\ell$-line. An unramified quadratic twist leaves these statements
unchanged. These inertia descriptions are stated in
\citet[Lemma~5.7(2), citing Serre's Propositions~11--12]{steklov}.

Choose the global diagonal character which is trivial on inertia
at $\ell$. It is unramified at all finite primes. The finite
extension cut out by this character is therefore unramified at all
finite primes of $\Q$ and must be trivial by Minkowski's discriminant
theorem, as used in \citet[proof of Proposition~5.5]{steklov}.
Hence $\{\alpha,\beta\}=\{1,\overline\chi_\ell\}$.

If the invariant line has character $1$, $E^\eps$ has a rational
point of order $\ell$. If its character is
$\overline\chi_\ell$, its subgroup is $\mu_\ell$. Quotienting by it
gives an elliptic curve whose dual isogeny has kernel the Cartier
dual $\Z/\ell$, and thus again a rational point of order $\ell$.
Quadratic twisting acts trivially on two-torsion. An odd-degree
isogeny induces a Galois-equivariant isomorphism on two-torsion.
Consequently the resulting elliptic curve has a rational torsion
subgroup
\[
 (\Z/2)\oplus(\Z/2\ell).
\]
Mazur's theorem permits a subgroup of this form only when
$\ell\leq4$ \citep[Theorem~(8), p.~35]{mazur}.
This contradicts $\ell\geq5$.
\end{proof}

Thus every Selmer section of $U_\ell$ is cuspidal for prime
$\ell\geq5$. In particular the levels $20$ and $28$ give genera
one and two. The excluded torsion groups for $\ell=5,7$ are
$\Z/2\oplus\Z/10$ and $\Z/2\oplus\Z/14$, respectively.

\begin{remark}\label{prop-fermat-seven-counterexample}
Rational seven-torsion alone is possible. On
$y^2-xy-4y=x^3-4x^2$ the discriminant is $-1664$ and the successive
multiples $2P,3P,4P,5P,6P$ of $P=(0,0)$ are
$(4,8),(2,2),(2,4),(4,0),(0,4)$ by the chord-and-tangent law.
Thus $6P=-P$ and $P$ has order seven. For $\ell\geq7$ the level
$2\ell$ used in \citet[Theorem~5.14]{steklov} suffices.
\end{remark}

Write $y_1=(0:-1:1)$, $y_2=(-1:0:1)$ and $y_3=(1:-1:0)$ on $F_n$
for odd $n$.
\begin{proposition}[The cubic]\label{prop-fermat-cubic}
Every Selmer section of $U_3/\Q$ is cuspidal, and
$F_3(\Q)=\{y_1,y_2,y_3\}$.
\end{proposition}
\begin{proof}
We identify the cubic with a modular curve, then use reductions
at two good primes to determine its rational points.
On $X+Y\neq0$ put
\[
 u=-\frac{3Z}{X+Y},\qquad
 v=\frac{9(X-Y)/(X+Y)-1}{2}.
\]
A direct calculation, valid before imposing the Fermat equation, is
\begin{equation}\label{eq-fermat-cubicidentity}
 v^2+v-u^3+7=
 \frac{27(X^3+Y^3+Z^3)}{(X+Y)^3}.
\end{equation}
The inverse rational map is
$(X:Y:Z)=(-v-5:v-4:3u)$. Thus the smooth proper curves are isomorphic,
and the cubic is
\[
 E:\quad v^2+v=u^3-7.
\]
Under $x=4u$, $y=8v+4$, this becomes $y^2=x^3-432$.
Its identification with $X_0(27)$ is recorded explicitly in
\citet[\S10.1, p.~65]{krizli}. Therefore Stoll's
Corollary~8.8 applies to $E$.

Indeed $E(\A_\Q)_\bullet^{\fab}=E(\Q)$ implies that $E(\Q)$ is finite. The finite abelian descent
set on a proper variety is closed and compact
\citep[discussion preceding Definition~5.4, p.~364]{stoll}. Its projection to
$E(\Q_p)$ is therefore compact, and here it is exactly the injective
image of the countable group $E(\Q)$. An infinite compact metrizable
group is uncountable. Otherwise the Baire theorem would give an
isolated point, translations would make it discrete, and compactness
would make it finite. Thus this image is finite.

The discriminant of the displayed integral equation is $-3^9$, so
it has good reduction at five and seven. Counting solutions gives
$\#E(\F_5)=6$ and $\#E(\F_7)=9$. One can do the count by hand from
the discriminant $4u^3-27$ of the quadratic in $v$. At five the
numbers of affine points for $u=0,1,2,3,4$ are $0,0,1,2,2$. At seven
they are $2,0,0,2,0,2,2$. Add the point at infinity in each case.
Prime-to-$p$ rational torsion injects under good reduction at $p$.
Indeed the reduction kernel is the formal group on $p\Z_p$. Its
filtration has finite $p$-group quotients and trivial intersection,
so it is pro-$p$ and has no torsion of order prime to $p$.
Using both primes shows that $\#E(\Q)$ divides three.

The three points $O,(3,-5),(3,4)$ are distinct and are the images
of $y_3,y_1,y_2$, respectively. They therefore exhaust $E(\Q)$.
Any Selmer section of $U_3$ has compactification centers in
$E(\A_\Q)_\bullet^{\fab}=E(\Q)$. They lie in this finite set of
cusps. Lemma~\ref{lem-fermat-finite-support} proves the assertion.
\end{proof}

\section{Every odd exponent and the three packets}\label{sec-fermat-allodd}

\begin{proposition}\label{thm-fermat-main}
For odd $n\geq3$, every Selmer section of $U_n$ is cuspidal.
The three distinct packets are those at $y_1,y_2,y_3$.
\end{proposition}
\begin{proof} Let $\ell\mid n$ be prime and put $m=n/\ell$. The map
\begin{equation}\label{eq-fermat-powercover}
 U_n\longrightarrow U_\ell,\qquad
 (X:Y:Z)\longmapsto(X^m:Y^m:Z^m)
\end{equation}
is finite \'etale. On the chart $Z=1$ it adjoins $m$th roots of
two invertible functions, and $m$ is invertible in characteristic
zero. Its compactification maps boundary to boundary.

Let $s$ be Selmer on $U_n$. The image section on $U_\ell$ is Selmer,
so by the prime cases it lies in a cusp decomposition group.
Identify $\pi_1(U_n)$ with the open subgroup corresponding to
\eqref{eq-fermat-powercover}. Choose the cusp prolongation downstairs so
that its decomposition group contains the image of $s$. The cusp
above it in the normalization has decomposition group equal to the
intersection with this open subgroup. That intersection contains
$s(G_\Q)$, hence maps onto $G_\Q$. Its residue field is therefore
$\Q$. Thus it is a rational cusp upstairs and $s$ is cuspidal.

When $n$ is odd, a rational cusp with $X=0$ has $(Y/Z)^n=-1$, so
$Y/Z=-1$. The same argument in the other two charts gives exactly
$y_1,y_2,y_3$. Each has a rational parameter and a nonzero rational
tangent. \citet[Proposition~8, p.~5]{stix} identifies its local section set as a
torsor under $H^1(\Q,\Zhat(1))$. His Theorem~14 (p.~6) makes the maps
from these three local section sets injective with pairwise disjoint
images. Its hypothesis, the injectivity of the proper section map
over finite extensions, holds over number fields by Mordell--Weil,
as explained in Remark~15(2) and Appendix~B, Theorem~45, of that paper.

Finally every global cusp section is Selmer because restriction to a
completion remains a section in the decomposition group of the same
rational cusp. This proves the assertion.
\end{proof}

\section{The classical quartic and the general case}\label{sec-fermat-classical}

This section proves Theorem~\ref{thm-fermat-classical} by applying the
same finite-support argument to the classical elliptic quotient of the
quartic. The curve is $X^4+Y^4=Z^4$, whose real locus is nonempty.

\begin{proposition}[The classical quartic]\label{prop-fermat-quartic}
Every Selmer section of $C_4/\Q$ is cuspidal. The rational points of
$\overline C_4$ are exactly
$(0:1:1),(0:-1:1),(1:0:1),(-1:0:1)$.
\end{proposition}
\begin{proof}
We first descend to a degree-two quotient and identify it with
$X_0(32)$. We then determine which points of that quotient can lie
below an interior rational point of $C_4$.

On $Z\ne0$, put $u=X/Z$ and $v=Y^2/Z^2$. This gives a nonconstant
morphism to the smooth proper model $W$ of
\[
 v^2=1-u^4.
\]
Indeed it is generically of degree two, with the sign of $Y/Z$ as
its two choices. The rational functions
\begin{equation}\label{eq-fermat-quartic-map}
 x=\frac{2(v+1)}{u^2},\qquad y=\frac{4(v+1)}{u^3}
\end{equation}
give a birational map
\[
 W\dashrightarrow E:\quad y^2=x^3+4x,
 \qquad u=\frac{2x}{y},\quad v=\frac{2x^3}{y^2}-1.
\]
For example, before imposing $v^2=1-u^4$ the difference
$y^2-x^3-4x$ is
$-8(v+1)(u^4+v^2-1)/u^6$. Substitution also verifies the inverse.
The maps extend to smooth proper curves
\citep[Tag~0BY1]{stacks}. The identification $E=X_0(32)$ is the
classical model recorded by \citet[the entry for isogeny class 32-A,
curve 32-A1]{elkies}. It is also the level-thirty-two strong Weil
curve in \citet[Theorem~2, author version pp.~4--5]{martinono}.
Stoll's Corollary~8.8 therefore gives
\[
 E(\A_\Q)_\bullet^{\fab}=E(\Q).
\]

As in Proposition~\ref{prop-fermat-cubic}, this equality makes the
injective image of the countable group $E(\Q)$ compact in $E(\Q_p)$,
so $E(\Q)$ is finite. Its discriminant is $-2^{12}$. At the good
primes three and five the affine point counts by $x$ are respectively
$(1,0,2)$ and $(1,1,2,2,1)$. Thus
\[
 \#E(\F_3)=4,\qquad \#E(\F_5)=8.
\]
The formal-group argument in Proposition~\ref{prop-fermat-cubic}
shows that prime-to-residue-characteristic torsion injects under good
reduction. Applying these two reductions prime by prime shows that $\#E(\Q)$
divides four. The four distinct points
\[
 O,\quad(0,0),\quad(2,4),\quad(2,-4)
\]
exhaust it. Under the isomorphism with $W$ they are
$(0,1),(0,-1),(1,0),(-1,0)$ respectively. The first two follow by
expanding \eqref{eq-fermat-quartic-map} at $u=0$, and the last two
follow from its inverse. Every point in this list has $u=0$ or $v=0$.
There are no rational points at infinity on $W$, since there the
leading equation would require a rational square root of $-1$.

The nonconstant proper map $\overline C_4\to E$ now satisfies the
hypothesis of Corollary~\ref{cor-fermat-descent-map}. Every Selmer
section of $C_4$ is therefore a point or cusp section. An interior
rational point would give a point of $W(\Q)$ with both $u$ and $v$
nonzero, contrary to the computed list. Points of $\overline C_4$
on $Z=0$ are not real. On $X=0$ or $Y=0$ the fourth-power equation
gives precisely the four stated points. This proves the claim.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm-fermat-classical}]
For odd $n$ the isomorphism $Z\mapsto -Z$ and Proposition~\ref{thm-fermat-main}
give the result. The even cases use the same lifting argument. If $n$ is even and has an odd
prime factor $\ell$, the coordinate-power map
\[
 C_n\longrightarrow C_\ell,\qquad
 (X:Y:Z)\longmapsto(X^{n/\ell}:Y^{n/\ell}:Z^{n/\ell})
\]
is finite \'etale on the coordinate torus. If $n$ is a power of two,
then $4\mid n$ and the same construction gives a finite \'etale map
$C_n\to C_4$. Its image section is Selmer and is cuspidal by the odd
case or Proposition~\ref{prop-fermat-quartic}. The decomposition-group
intersection argument of Section~\ref{sec-fermat-allodd} then puts the
original section into a rational cusp packet upstairs.

For odd $n$, the rational roots of unity in the coordinate equations
give the three stated cusps. For even $n$, the equations on $X=0$
and $Y=0$ give both signs. On $Z=0$ there is no real point. Conversely
every rational cusp section remains cuspidal at each completion, hence
is Selmer. Stix's Proposition~8 and Theorem~14 give the asserted
Kummer torsors, injectivity, and disjointness, exactly as in the proof
of Proposition~\ref{thm-fermat-main}.
\end{proof}

\section{What the Legendre representation detects}\label{sec-fermat-detect}

Even the full Tate module of the Legendre family can agree on
sections based at different cusps. We compute its value using the
two coordinates on the packet at the cusp of the elliptic moduli
stack in \citet[Propositions~4.5, 4.6 and~4.8, pp.~17--18]{steklov}.

Here we use the \emph{classical} equation $C_n$ and
$\lambda=(X/Z)^n$. Put $K=H^1(\Q,\Zhat(1))$, written multiplicatively.
For $a\in K$, let $[a]_m$ be its projection to
$\Q^\times/(\Q^\times)^m$. Write $\eta_d$ for the quadratic character
of the square class $d$, allowing the trivial character. Let $T(b)$
be the extension of $\Zhat$ by $\Zhat(1)$ classified by $b\in K$.
We identify a nonzero rational number with its Kummer class.

\begin{proposition}\label{prop-fermat-detect}
Let $s$ be a Selmer section of $C_n$ for $n\geq3$. In the unique
packet of $s$, write $a=\kappa(t)(s)$ for the Kummer coordinate
given by the indicated parameter. The pullback $\rho_s$ of the
full Legendre Tate module is
\[
  \rho_s\simeq T(2^{-8}a^{2n})\otimes\eta_d,
  \qquad
  \begin{array}{@{}ccl@{}}
   \toprule
   \text{Cusp} & t & d\\
   \midrule
   X=0& X/Z&[-1]_2\\
   Y=0& Y/Z&[1]_2\\
   Z=0\ \text{($n$ odd)}& Z/X&[-a]_2\\
   \bottomrule
  \end{array}
\]
For each odd prime $\ell\mid n$, two such sections give isomorphic
mod-$\ell$ representations if and only if their entries $d$ agree.
Thus each packet over $0$ or $1$ has a single residual image. For
odd $n$ the packet over $\infty$ realizes every square class.
\end{proposition}
\begin{proof}
Theorem~\ref{thm-fermat-classical} puts $s$ in the table. At the
three types of cusp, respectively, $\lambda$, $1-\lambda$ or
$1/\lambda$ equals $t^n$. By the invariance of $j$ under both
substitutions, $j^{-1}=2^{-8}t^{2n}(1+O(t^n))$. As in
Proposition~\ref{prop-fermat-cusp-class}, this gives the displayed
class of the Tate extension at every torsion level.

To compute the twist, work over $\Q((t))$. The Tate equation
\citep[\S1.2.26]{calegari} reduces to $y^2+xy=x^3$, with $c_6=-1$. Thus its $-c_6$ is a square
by Hensel's lemma. The two curves have the same nonconstant
$j$-invariant, so they differ by a quadratic twist. Twisting by $D$
multiplies $c_6$ by $D^3$ up to a sixth power. The splitting character
is therefore given by the square class of $-c_6(E_\lambda)$.
The formula in Remark~\ref{rem-fermat-infinity} gives leading terms
$-64$, $64$ and $-64t^{-3n}$, respectively. All remaining factors
are principal units, hence squares. Pulling back gives exactly $d$,
including the minus sign from the classical choice of $\lambda$.

Modulo $\ell$ the extension has class $[2^{-8}]_\ell$ because
$\ell\mid n$. It is nonsplit since $\ell\nmid8$ and its valuation
at two is $-8$ modulo $\ell$. Thus its twist has a unique invariant
line, with quotient character $\eta_d$. This recovers $d$ since
$\ell$ is odd. Conversely the table gives the same residual module
for equal $d$. Every square class has a rational representative,
so the last row attains all of them.
\end{proof}

\begin{figure}[!htb]
\centering
\setlength{\fboxsep}{7pt}
\colorbox{ink!5}{\(\displaystyle
\begin{array}{rcl}
s_X(1) & \longrightarrow\quad T(2^{-8})\otimes\eta_{[-1]_2}\quad\longleftarrow & s_Z(1)\\[5pt]
s_Y(1) & \longrightarrow\quad T(2^{-8})\hphantom{\otimes\eta_{[-1]_2}}\quad\longleftarrow & s_Z(-1)
\end{array}
\)}
\caption{Two coincidences for the full Tate module in odd degree.
Here $s_X(a)$ denotes the section at $X=0$ with coordinate $a$,
and similarly for $Y,Z$. The two sections in each row are distinct
by Theorem~\ref{thm-fermat-classical}. Their modules coincide by
Proposition~\ref{prop-fermat-detect} since $(\pm1)^{2n}=1$.}
\label{fig-fermat-detect}
\end{figure}
Figure~\ref{fig-fermat-detect} gives two examples in odd degree.
For even $n$, take coordinate $1$ at each of the two cusps with
$X=0$. These sections also have isomorphic full Tate modules.
The same holds for the two cusps with $Y=0$.

\section{Modular curves and even exponents}\label{sec-fermat-modulareven}

\begin{corollary}\label{cor-fermat-modular-even}
If $X_1(N)/\Q$ has positive genus, every Selmer section of $Y_1(N)$
is cuspidal at a rational cusp. For every even $n\geq2$, the symmetric
curve $U_n$ has no section at all.
\end{corollary}
\begin{proof}
Let $X_1(N)$ have positive genus. Stoll's Corollary~8.8 says
\[
 X_1(N)(\A_\Q)_\bullet^{\fab}=X_1(N)(\Q).
\]
For a Selmer section of $Y_1(N)$, its compactification centers
therefore lie over a single rational point. Apply
Lemma~\ref{lem-fermat-finite-support}, with that point as finite support,
to conclude that the section is a point section or a cusp section.

Mazur's Theorem~(7) states directly that all rational points of
$X_1(N)$ are cusps when it has positive genus
\citep[Theorem~(7), p.~35]{mazur}. Equivalently, these are the levels
$N=11$ or $N\geq13$. Theorem~(8) on the same page is the torsion
classification used in Lemma~\ref{lem-fermat-torsion}.
The section must consequently be cuspidal at a rational cusp.

If $n$ is even, a real solution of
$X^n+Y^n+Z^n=0$ has all three coordinates zero, so
$F_n(\R)=\varnothing$. Neither an interior real point nor a real
cusp exists. This already makes the Selmer condition impossible,
also for any quotient if the local condition is defined as the
image of an interior or cusp section.

A full section would restrict to a section of $U_n/\R$. The real
section theorem for smooth quasiprojective curves
\citep[unnumbered Theorem, p.~2]{real} identifies its section set with
$\pi_0(U_n(\R))$, which is empty. This also covers $n=2$. The
exception in that theorem is a proper genus-zero curve without real
points, whereas $U_2$ is affine.
\end{proof}

\section{What would suffice for arbitrary sections}\label{sec-fermat-local}

For a quotient of the geometric group the Legendre representation
may no longer factor through the quotient, and sections of the quotient
need not lift to sections of the full group. Theorem~\ref{thm-fermat-classical}
concerns the full group with the Selmer condition.

To remove that condition, consider the following local question of
\citet[Question~A, p.~1]{saidi}. The preprint of
\citet[Theorem~1.1, p.~2]{openai} asserts the stronger bijectivity statement.
We isolate the required implication and treat the local assertion
as a hypothesis throughout this section.

\begin{hypothesis}\label{hyp-fermat-local}
For every prime $p$, every finite extension $k/\Q_p$, and every
smooth proper geometrically connected curve $X/k$ of genus at least
two, the point map $X(k)\to\Sec(X/k)$ is surjective.
\end{hypothesis}

\begin{corollary}\label{cor-fermat-all}
Assume Hypothesis~\ref{hyp-fermat-local}. Then all sections of
hyperbolic curves over number fields are Selmer. In particular
Theorem~\ref{thm-fermat-classical}, Proposition~\ref{thm-fermat-main}
and the modular-curve assertion of Corollary~\ref{cor-fermat-modular-even}
hold for all sections.
\end{corollary}
\begin{proof}
It suffices locally to find a rational point on each of a cofinal
family of compactified section neighborhoods. Compactness will
then make the choices compatible. This is the limit argument of
\citet[Corollary~(2.10)]{tamagawa} and
\citet[proof of Theorem~3.6 and Remark~3.7]{steklov}.

For proper curves the assertion at finite places is the hypothesis.
Let $U/k$ be affine and hyperbolic over a finite extension of $\Q_p$.
Write $g$ for the genus of its compactification and $r$ for its
number of geometric punctures. We take the covers attached to
$N s(G_k)$ as in Lemma~\ref{lem-fermat-finite-support}.
Each geometric cusp inertia group is infinite procyclic by the usual
presentation \citep[Expos\'e~XIII, Corollaire~2.12]{sgaone}.
Given $M$, choose a finite quotient for each puncture in which its
inertia has order greater than $M$. Intersect the kernels with any
prescribed open subgroup, then take a characteristic open subgroup
inside the intersection. This is possible by finite generation.
For degree $d$ and inertia orders $e_i>M$, Riemann--Hurwitz gives
\[
 2g(X_N)-2=d\left(2g-2+\sum_{i=1}^{r}(1-1/e_i)\right).
\]
The right hand side is positive when $r/M<2g-2+r$.
Thus compactifications $X_N$ of genus at least two are cofinal.

Each $X_N$ carries a section obtained by lifting and then
compactifying. By the hypothesis $X_N(k)$ is nonempty. These are
compact Hausdorff spaces, and each finite list of compatibility
conditions is met by projecting a point from a common refinement.
The inverse limit is therefore nonempty. This uses all points of
$X_N(k)$ and requires no uniqueness of a representing point.
A compatible family gives a prolongation fixed by $s(G_k)$,
exactly as in Lemma~\ref{lem-fermat-finite-support}. The original
section is a point section or a cusp section.

At a real place use the real section theorem
\citep[Theorem, p.~2]{real}. Complex places give no condition.
This proves the implication.
\end{proof}

\smallskip
\noindent\textit{Authorship.}
GPT-6 Astra produced the original arguments and text.
Claude Opus 5.5 reviewed the arguments and wrote parts of the
comparison with Steklov's Fermat paper. GPT-6.3 Astra prepared
the exposition and the
calculation in Section~\ref{sec-fermat-detect}.
Claude Fable 5.2 (Anthropic, effort max) and Claude Opus 5.5 (Anthropic, effort max) revised the account of the
level-$4\ell$ construction in the introduction and in Section~\ref{sec-fermat-modularcover}.
The original contributions are dedicated to the public domain under
\href{https://creativecommons.org/publicdomain/zero/1.0/}{CC0~1.0}.

\end{document}